%% file: main.tex
\documentclass[11pt,a4paper]{article}
\pdftrailerid{}
\input{estilo.tex}

\newcommand{\ResearchAdrian}{Adrián Castro Puertas}
\ResearchSetup{The minimum order of a bipartite graph\texorpdfstring{\\}{ }that is not 4-choosable}{\ResearchAdrian}{Four-list colouring of bipartite graphs}{Graph theory}{Preprint}
\renewcommand{\ResearchAuthor}{\ResearchAdrian\\[2pt]
  {\small\href{https://orcid.org/0009-0002-2789-4772}{ORCID 0009-0002-2789-4772}}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{computation}[theorem]{Finite check}
\newcommand{\Z}{\mathbb Z}
\newcommand{\file}[1]{\texttt{#1}}
\newcommand{\bin}[2]{\binom{#1}{#2}}
\newcommand{\op}{\mathrm{opp}}

\begin{document}
\ResearchOpening
\begin{abstract}
A bipartite graph can fail to be colourable from lists of four colours
on 40 vertices, as shown by Hanson, MacGillivray and Toft.
We prove that every bipartite graph on at most 39 vertices is
4-choosable. Thus the minimum total order is 40.
Our computer-assisted proof treats two families of signed lists
simultaneously with their shorter restrictions. A proposed table of
necessary conditions on the six list counts is certified by descent
on the palette size and a weight. To distinguish families with the
same counts we track incidences on up to six marked colours.
Extending a marked set by one colour gives an exact vector sum.
Integer tests on such sums exclude all remaining cases. We specify
the finite checks and the conditions under which information may
be shared between equal incidence types.
\end{abstract}

\section{The question}

Give each vertex of \(K_{19,20}\) a list of four distinct colours. The
lists may be different at every vertex, and the number of colour
names is unrestricted. Can we always choose a colour from each list
so that adjacent vertices receive different colours? The analogous
question for \(K_{20,20}\) has a negative answer. Even a positive
answer for \(K_{19,20}\) would leave the other bipartitions of 39 to
consider.

A graph is \emph{4-choosable} if such a proper colouring exists for
every assignment of four-element lists. Write \(n(4)\) for the least
\emph{total} number of vertices of a bipartite graph that is not
4-choosable. This is the four-colour case of Erd\H{o}s problem
\#629 \cite{problem,ert}.

\begin{theorem}\label{thm:main}
Every bipartite graph on at most 39 vertices is 4-choosable.
Consequently \mbox{\(n(4)=40\)}.
\end{theorem}

This is a computer-assisted theorem. The proof uses the three
finite checks stated below. The mathematical argument specifies
what each check must establish and why the exclusions suffice.
Section~\ref{sec:replay} describes the separate verification files
and the scope of the tests.

\subsection{Earlier work and the difference at order 39}

Erd\H{o}s, Rubin and Taylor \cite[pp.~128--129]{ert} related the
problem to Property~B. A two-colouring of the colour names in
which every list uses both colours certainly suffices. For lists on
two sides we need only one of the two colours in each list, prescribed
by its side. Consequently, an unsigned hypergraph with no such
two-colouring does not by itself give a bad assignment of the same
size. One can put every edge on both sides at a cost of two vertices
per edge.

The upper bound is due to Hanson, MacGillivray and Toft
\cite[Theorem~3 and Corollary~3.1]{hmt}. We recall their construction
in Section~\ref{sec:upper}. Kadalge \cite{order} proved 4-choosability
through order 32. In a separate preprint \cite[Theorems~1--4 and
Corollary~5]{palette} he showed that any failure through 39 would
give one on 12 to 21 colours with every pair of colours occurring
together. For instance, the lower bounds on the total for 12 and
21 colours in that reduction are 36 and 37, respectively. Neither
excludes total 39. Kadalge \cite[Section~6.4]{palette} also records
both examples in Section~\ref{sec:upper}. Castro Puertas \cite[Theorem~1]{c33} proved
4-choosability through 33, using, in particular, identifications of
colours after fixing others. We use the classical
split and identification arguments \cite{ert,hmt} and the terminology
of a \emph{jam} from this line of work.

Our contribution is the lower bound through 39. We do not import
the lower bounds or computational certificates in
\cite{order,palette,c33}. We prove a single statement that includes
the necessary smaller-palette claims. The extra statements concern
lists of lengths two and three arising in the proof. They give no
claim here about the minimum order for any other list size.

\subsection{A guide to the argument}

A small obstruction has two competing features. Identifying colours
can make its palette small, while assigning colours can make its lists
short. We allow short lists from the outset. A table records which
numbers of lists of each length and sign we are prepared to leave
open. There is no need to realize a single row of this table. One
must instead exclude a least counterexample to its necessity and
also exclude a least all-four counterexample, whether listed or not.

The main local calculation is a count in two orders.
For example, if exactly three positive four-lists meet a marked set
in precisely the same pair, they contribute six incidences outside
the marked set. Each possible new colour must give one of a set of
vectors of contributions, with many similar demands to meet
simultaneously. Even when each coordinate separately can sum to its
target, a linear combination may make the joint demand impossible.
We use this observation successively on larger marked sets.
The delicate point is that distinct colours may make identical
contributions. Our tests allow repetitions and only remove a type
when its presence would violate a necessary condition.

\section{Signed lists and the upper bound}\label{sec:upper}

Complete the graph between its two shores. Write a positive occurrence
for each list on the first shore and a negative one for each on the
second. The points of the palette are the original colour names.
A \emph{split} assigns red or blue to each point so that every positive
occurrence contains a red point and every negative occurrence a blue
point. An instance with no split is a \emph{jam}. We count occurrences
with multiplicity, even when the underlying sets coincide.

A split colours the completed graph by choosing a point of the required
colour at each vertex. Conversely, in a proper colouring of the
complete bipartite graph the points used on the two shores are disjoint.
Colour them red and blue, respectively, and assign the rest arbitrarily.
Thus it suffices to rule out jams for the lower bound. For the upper
bound a jam gives an obstruction on the complete bipartite graph itself.
An empty shore can never give a jam of nonempty lists.

We spell out two instances of the even construction of Hanson,
MacGillivray and Toft \cite[pp.~190--191]{hmt}, who trace the
construction to Abbott and Hanson. Start with the pairs
\[
  \{0,1\},\quad \{2,3\},\quad \{4,5\},\quad \{6,7\}.
\]
Of their sixteen transversals, give those with odd sum positive sign
and those with even sum negative sign. For each original pair \(P\)
and each signed auxiliary pair \(Q\), add \(P\cup Q\) with the sign of
\(Q\). Either choice below supplies six auxiliary occurrences.
\begin{itemize}
\item On \(\{8,9,10\}\) use all three pairs on each side. The two
shores have sizes \(8+4\cdot3=20\) and \(20\).
\item Use \(\{8,9\}\) and \(\{10,11\}\) on the positive side and their
four transversals on the negative side. The shore sizes are \(16\)
and \(24\).
\end{itemize}
If some original pair is entirely blue and another entirely red,
the auxiliary pairs must themselves admit a split. This fails by
majority in the first system. In the second, a red point chosen in
each positive pair gives an all-red negative pair.

Otherwise some colour is available in all four original pairs. If
one of them has both points of that colour, we can form transversals
of that colour of either parity. One violates its sign. In the remaining
case each pair is split. The all-red and all-blue transversals have the
same parity since they differ in all four choices. Again one violates
its sign. This proves \(n(4)\le 40\) without computation.

\section{A simultaneous induction}\label{sec:induction}

From now on allow lengths \(2,3,4\), still with distinct points in
each occurrence, and at most 39 occurrences in total. The
\emph{signature} and its cumulative vector are
\begin{align*}
 t&=(p_2,p_3,p_4,n_2,n_3,n_4),\\
 c(t)&=(p_2,p_2+p_3,p_2+p_3+p_4,\ n_2,n_2+n_3,n_2+n_3+n_4).
\end{align*}
Here \(p_k,n_k\) count the occurrences of length \(k\) on the two
sides. Write \(s\preceq t\) if \(c(s)\le c(t)\) coordinatewise.
Adding an occurrence or shortening one, within our domain, moves
upwards in this order.

\subsection{The table and the claim}

A row of the table consists of an integer \(r\) and a signature \(s\).
Use the union of the 42 rows of \file{five.txt} and the 8,553 rows
of \file{envelope.txt} in the verification files, together with all
their sign exchanges. The exact files are specified in
Section~\ref{sec:replay}. Define
\[
 \rho(t)=\min\{r:(r,s)\text{ is a row and }s\preceq t\},
 \qquad \min\varnothing=+\infty .
\]
Call \(t\) \emph{admitted at \(q\)} if \(\rho(t)\le\max(5,q)\).
Admission is preserved by increasing \(q\) and by increasing \(t\)
in the cumulative order. It is an allowance for a possible jam.
An admitted signature need never occur in one. In particular,
\(\rho(t)=5\) gives no lower bound of five on the number of used
points.

The second file is a proposal for the induction statement. To see the freedom in choosing it,
adding a row can spare some direct exclusions but can also weaken
tests on every larger palette. We verify the following two assertions
together, for the \emph{given} table.
\begin{proposition}\label{prop:induction}
On at most 22 points, within the above domain, every jam is admitted
at its palette size. There is no jam consisting solely of four-sets,
including among the admitted signatures.
\end{proposition}

The size restriction suffices. Identify any two points occurring
together in no list. Lengths are unchanged and any split after the
identification lifts by giving the two points the same colour. Remove
unused points. Iterate until every pair occurs together. If \(q\)
points remain, each has degree at least \(\lceil(q-1)/3\rceil\).
There are at most \(4\cdot39=156\) incidences, whereas
\(23\cdot8>156\). This reduces a jam to at most 22 points. For a jam
of four-sets the reduction preserves all lengths and both shore sizes.

\subsection{The base}

Pad a palette of size at most five to size five. In the all-four case
a partition into two and three points always works. For the other
assertion index the \(2^5\) binary assignments by their sets of red
points. For each signed list \(A\) let \(V(A)\) comprise the assignments
violating it, and put \(e(A)=c(t_A)\) for its one-list signature.
A jam is exactly a cover by the sets \(V(A)\).

For a set \(U\) of assignments, let \(M(U)\) be the componentwise
minimal cumulative costs of covers of \(U\). With \(M(\varnothing)
=\{0\}\), choose any \(u\in U\) when \(U\ne\varnothing\) and use
\[
 M(U)=\min_{\le}\!
 \bigcup_{A:\,u\in V(A)}
 \{e(A)+w:w\in M(U\setminus V(A))\}.
\]
Indeed every cover has a member violating \(u\), and every such
completion covers \(U\). Discarding dominated costs before addition
is valid by translation invariance. The argument strictly decreases
\(|U|\), and repeated lists cannot improve a cost.

\begin{computation}[Base]\label{check:base}
For all 32 assignments the recurrence gives 42 minimal vectors.
Converting each cumulative triple to successive differences and
prefixing \(5\) reproduces \file{five.txt}.
\end{computation}
It follows that any jam on at most five points is admitted. No
assumption about the second input file is needed here.

\subsection{What a least violation would imply}

Suppose Proposition~\ref{prop:induction} fails. Among jams witnessing
either failure, choose one minimizing first the number \(q\) of
\emph{used} points and then the integer
\[
                  W=\sum_A 5^{4-|A|}.
\]
Thus \(6\le q\le22\). Any jam obtained within the domain on a
smaller palette must be admitted, even if its weight has increased.
If a modification leaves \(q\) unchanged but decreases \(W\), the
same conclusion holds.

\begin{lemma}\label{lem:minimal}
Every pair occurs together. Every occurrence is essential. On each
sign the lists form an antichain without repetitions. Each point occurs
on both signs. For every occurrence \(A\) and every \(x\in A\), some
opposite occurrence \(B\) has \(A\cap B=\{x\}\).
\end{lemma}
\begin{proof}
A merger of a missing pair would preserve a violation. If deleting a
list left a jam, non-admission would persist by the cumulative order
when that was the failure, and uniform length four would persist in
the other case. Deletion decreases \(W\) if it does not decrease \(q\).
This gives essentiality and rules out repetitions and containments
on one side. At a point occurring on only one side, all incident
lists could be met simultaneously by that point, making their removal
harmless to failure.

Take a split after deleting \(A\). It must miss \(A\). Change just
\(x\) to the colour required by \(A\). A newly violated opposite list
contains \(x\) and avoids \(A\setminus\{x\}\), since all those other
points still have the colour required by the opposite sign.
\end{proof}
We call the last conclusion the \emph{private singleton condition}.
These conclusions concern the chosen minimum. We do not assume them
for an arbitrary restriction.

\begin{lemma}[Forced intersections]\label{lem:cross}
Let \(A,B\) have opposite signs, lengths \(i<4\) and \(j\), respectively.
Consider the signature obtained by replacing one occurrence of the
class of \(A\) by \(j\) occurrences of its sign and length \(i+1\).
If the new total is at most 39 and this signature is not admitted
at \(q\), every occurrence of the first class meets every occurrence
of the second.
\end{lemma}
\begin{proof}
For disjoint \(A,B\), replace \(A\) by all \(A\cup\{b\}\), \(b\in B\).
Every split meeting \(B\) gives at least one such \(b\) the colour
wrong for \(A\), so a split of the new family would meet \(A\).
The resulting jam has weight contribution from these new occurrences
equal to \(j/5<1\) times the old contribution of \(A\). This contradicts
minimality.
\end{proof}
This test at the current \(q\) uses the weight. An induction on the
number of occurrences would not justify it. We may try either order
of the two classes when its hypotheses hold.

\section{Tests on a marked set}\label{sec:local}

We now give necessary conditions for this least violation. A failed
condition excludes a possibility. Passing any collection of tests
need not produce a set system.

\subsection{Restrictions}\label{sec:children}

Fix red or blue on some marked points and, optionally, identify
other marked points in disjoint blocks. Discard each list meeting
a fixed point of its required colour. In any other list delete
fixed points and count each block it meets just once. A split of the
result would lift to one of the original family. Every nontrivial
operation here decreases the palette. With \(f\) points fixed and
blocks \(B\) of size at least two, use
\[
                       r=q-f-\sum_B (|B|-1)
\]
as an upper bound on the new size. Some points may have become
unused. Lists may now repeat, coincide across signs, or even have
size zero or one.

\begin{lemma}\label{lem:child}
Suppose \(r<q\). Every such restriction of a least violation passes
the following test. To retain a restriction is to end the test
without exclusion.
\begin{enumerate}
\item Retain if a list is empty or both signs have a singleton.
\item With no singleton and no empty list, require admission at \(r\).
\item With singletons of just one sign, require a nonempty opposite
family. Retain if there are at least two singletons or an opposite
list of length two.
\item In the remaining case remove the unique singleton, keep all
other counts of its sign and shorten all opposite lists by one in
the counts. Require admission at \(r-1\).
\end{enumerate}
\end{lemma}
\begin{proof}
The first two rules follow from permissiveness and descent,
respectively. With only one sign and no empty list, a constant
assignment would suffice. For the last rule fix the forced point.
Remove the lists it meets correctly and delete it from the opposite
lists. Also shorten by one each opposite list that did not contain
it, choosing any member to delete. This only makes the requirements
harder. The resulting jam still has lengths at least two, has total
at most 39 and uses at most \(r-1\) points. It is admitted by descent.
Restoring in the counts the discarded non-singletons of the first
sign increases the cumulative vector. This justifies the test even
when those restored counts cannot be realized on \(r-1\) points.
\end{proof}

There is an extra test after fixing just one point without producing
a singleton. If \(q>6\) and the residual signature is not admitted
at \(q-2\), the restriction must use all \(q-1\) points, cover all
their pairs and use both signs at each point. Otherwise drop an
unused point, merge a missing pair or satisfy a point used by only
one sign. This would give a jam on at most \(q-2\) points with a
weakly smaller signature, contradicting descent and upward closure.
We use this conclusion only in this circumstance.

\subsection{Counting lists and assignments}

Index the six classes by \(j\), with length \(k_j\), sign as in \(t\),
and count \(t_j\). Write \(kt\) for the vector with entries \(k_jt_j\),
and similarly for other coordinatewise products. Pair coverage and
coverage of each layer of the binary cube imply
\begin{align}
 \sum_j \bin{k_j}{2} t_j &\ge \bin q2, \label{eq:pairs}\\
 \sum_{k=2}^4\left(p_k\bin{q-k}{b-k}
           +n_k\bin{q-k}b\right)&\ge \bin qb \qquad(0\le b\le q).
 \label{eq:layers}
\end{align}
A binomial coefficient outside its range is zero. In
\eqref{eq:layers} there are \(b\) blue points. A violated positive
list must be entirely blue, a violated negative one entirely red.
Every assignment contributes at least once on the left.

For a marked set \(X\) and \(S\subseteq X\), write \(H(S)\) for
the vector counting lists containing \(S\), and \(h_X(S)\) for the
vector counting lists whose intersection with \(X\), their
\emph{trace}, equals \(S\). In particular \(H(\varnothing)=t\).
Recover exact traces by decreasing subset size, using
\begin{equation}\label{eq:invert}
          h_X(S)=H(S)-\sum_{S\subsetneq T\subseteq X}h_X(T).
\end{equation}
Every entry must lie between zero and \(\bin{q-|X|}{k_j-|S|}\).
For fixed \(S\) and one sign there is the stronger condition
\begin{equation}\label{eq:chain}
 \sum_{j\text{ of this sign}}
 \frac{h_X(S)_j}{\bin{q-|X|}{k_j-|S|}}\ \le\ 1 ,
\end{equation}
omitting terms of zero capacity after requiring zero count.
The exterior parts of lists with this trace form an antichain by
Lemma~\ref{lem:minimal}. Initial segments of a random ordering of
the exterior meet it at most once in total, and the sum is the
expected number of hits. The same lemma forbids a proper same-sign
superset of a whole list inside \(X\). If a list contains \(X\),
each singleton of \(X\) must occur as an exact opposite trace.

Crucially, the trace counts also suffice to compute all the residual
lengths for any specified restriction on \(X\). A list of length \(k\)
and trace \(S\) that is not discarded has length \(k-|S|\) plus
the number of free blocks met by \(S\), with unassigned single points
counted as singleton blocks. Thus no knowledge of the exterior names
is needed for Lemma~\ref{lem:child}.

\subsection{Extending by one point}

\begin{lemma}[Extension sum]\label{lem:sum}
For every class \(j\) and every \(S\subseteq X\),
\begin{equation}\label{eq:extend}
 \sum_{z\notin X} h_{X\cup\{z\}}(S\cup\{z\})_j
             =(k_j-|S|)h_X(S)_j .
\end{equation}
\end{lemma}
\begin{proof}
Each list counted on the right has exactly \(k_j-|S|\) exterior
points, each giving one term on the left.
\end{proof}
This includes \(S=\varnothing\). All coordinates must be met by
the \emph{same} \(q-|X|\) choices. In particular any positive entry
of \(h_X(S)\) for \(|S|<k_j\) needs at least one extension positive
there. There is no distinctness condition on the vectors supplied
by different exterior points.

\section{Certifying impossible sums}\label{sec:cuts}

We give the arithmetic behind the exclusions separately from the
generation of rows. This distinction matters because a list of
directions in a data file would be useless as a certificate if it
could eliminate a row on its own.

\begin{lemma}\label{lem:cut}
Suppose \(g\) is a sum of \(m>0\) rows, with repetition, from a
nonempty finite set \(V\subset\Z^d\). For any integer linear form
\(L\), put \(l=\min_{v\in V}L(v)\), \(u=\max_{v\in V}L(v)\) and
\(d_L=\gcd_{v\in V}(L(v)-l)\). Then
\begin{align}
 ml\le L(g)&\le mu, &
 L(g)-ml&\equiv0\pmod{d_L}\quad(d_L>0).\label{eq:cut}
\end{align}
Every row \(v\) used in this sum satisfies
\begin{equation}\label{eq:delete}
       L(g)-(m-1)u\le L(v)\le L(g)-(m-1)l.
\end{equation}
\end{lemma}
\begin{proof}
Sum the intervals and the congruences for the \(m\) terms. For
\eqref{eq:delete} sum the intervals for all terms other than one
specified occurrence of \(v\).
\end{proof}

It is therefore sound to reject on failure of~\eqref{eq:cut}, or
on an empty set of available rows, and to delete individual rows
failing~\eqref{eq:delete}. After each deletion the argument applies
afresh. The checker tries coordinates, sums and differences of two
coordinates in dimensions at most 12, and selected integer linear
forms. A test may be omitted. For example, the congruence need only
be tried when the interval test cannot delete anything. Every
effective test uses the current rows and required sum.

We also need sums constrained by inequalities. For a required sum
\(b\) in some coordinate replace its value \(a\) on each row by
\(ma-b\), reversing the sign for a lower bound. Now the total in
each coordinate must be zero for an equality and nonpositive for
an inequality. A linear combination strictly positive on every
available row is a contradiction if its coefficients at inequality
coordinates are nonnegative. Also, a nonnegative coordinate with
nonpositive required total must vanish on all used rows. Equality
coordinates admit the reversed test too.

The routines \file{has\_mean} and \file{joint} search for these
strict separators by adding a row of least current score to the
coefficient vector, truncating negative coefficients at inequality
coordinates to zero. A contradiction requires a strict integer test
on all available rows. The number of attempts affects which
contradictions are found. Exhausting the attempts proves nothing.

\section{The general check}\label{sec:general}

The general computation is organized by \((q,t)\). We first
describe the division of labour between the two remaining checks.
Reserve the following grid of all-four instances, where \(a\) is the
smaller shore size and \(N\) the total,
\begin{equation}\label{eq:grid}
    N\in\{38,39\},\qquad 12\le q\le22,\qquad
    16\le a\le19,\qquad t=(0,0,a,0,0,N-a).
\end{equation}
This is convenient even though some of these entries are not
admitted. Indeed, the only table generators capable of admitting
an all-four signature themselves contain no shorter list. Up to
sign exchange their triples \((r,p_4,n_4)\) are
\[
             (12,18,21),\ (12,19,20),\ (13,17,22),\ (14,16,23).
\]
Each has total 39. In our domain a uniform signature above one of
them must have exactly the indicated shore sizes. Thus 41 of the
88 grid entries are admitted, all at total 39. The other 47 go
through the same separate test.

For \(6\le q\le22\), outside~\eqref{eq:grid}, only non-admitted
signatures could now give a least violation. We describe the general
test for these, retaining both signs and all three lengths as
separate coordinates. A \emph{label} records counts on a small
number of points. It may stand for many placements in one or more
families. The tests will require \emph{necessary} local extensions
of a placement, without requiring that a choice of these extensions
can be made globally consistent.

\subsection{One point and two points}

Apply~\eqref{eq:pairs} and~\eqref{eq:layers}. A point \(u\) has profile
\(x=H(\{u\})\). Enumerate \(0\le x\le t\), requiring both signs,
\(\sum_j(k_j-1)x_j\ge q-1\), the two trace chain bounds on each
sign and both assignments of \(u\). Put \(D=kt\). The \(q\) point
profiles must sum to \(D\).

For points \(u,v\) with profiles \(x,y\), form a pair label from
the unordered endpoint profiles and \(m=H(\{u,v\})\). Allow \(x=y\).
The four traces in the order neither, \(u\) only, \(v\) only, both
are
\begin{equation}\label{eq:pairtrace}
              t-x-y+m,\qquad x-m,\qquad y-m,\qquad m .
\end{equation}
Enumerate every \(m\) making these counts nonnegative and within
their capacities. Require the chain bounds and \(m\ne0\).
The slots at \(u\) for other points must satisfy
\[
             \sum_j(k_j-1)x_j\ \ge\ q-2+\sum_j m_j
\]
since \(v\) takes \(\sum_jm_j\) slots. Apply the same rule at \(v\).
Any occurrence through this pair needs, on the opposite sign, a
list through \(u\) avoiding \(v\) and one through \(v\) avoiding \(u\).
A whole two-list forbids longer same-sign lists through the pair.
Test the identification of \(u,v\) and, for \(q\ge7\), all four
assignments. When the extra test of Section~\ref{sec:children}
applies at one endpoint, the other must still have both signs and
at least \(q-2\) slots in that restriction.

With \(u\) fixed, the \(q-1\) neighbours supply a sum
\begin{equation}\label{eq:neighbour}
           \sum_{v\ne u}(y,m)=\bigl(D-x,(k-1)x\bigr).
\end{equation}
The second component counts each occurrence through \(u\) once
for each of its other points.

Two additional inequalities couple opposite signs. Write
\(x_{\op(i)}\) for the number of opposite lists through \(u\) for
class \(i\). For \(x_i>0\),
\begin{equation}\label{eq:charge}
 \sum_{v\ne u}\ \sum_{j\text{ opposite }i}
 \frac{m_i m_j}{\min(k_i-1,k_j-1)}
 \ \le\ x_i\bigl(x_{\op(i)}-1\bigr).
\end{equation}
For an \(i\)-list through \(u\) and an opposite \(j\)-list through
\(u\), the numerator counts their common points other than \(u\).
The contribution of this pair is at most one. For each first list
there is at least one choice of the second contributing zero, by
the private singleton condition. Multiplication by six clears all
denominators.

If classes \(i,j\) must intersect by Lemma~\ref{lem:cross}, then
\begin{equation}\label{eq:forced}
       \sum_u x_i x_j\ge t_i t_j,\qquad
       \sum_{v\ne u}m_i(y_j-m_j)\ge x_i(t_j-x_j).
\end{equation}
The first inequality counts an intersecting pair once for each
common point. The second counts pairs with \(u\) in the first member
only, using their common points \(v\). Use both orders in the second.
These constraints can be combined with the global and local profile
sums by the signed separation test of Section~\ref{sec:cuts}.

\subsection{Triangles and their orientations}\label{sec:triangles}

For \(q\ge8\), when necessary, extend the pair \(uv\) to \(uvw\).
Let \(z\) be the profile at \(w\), let \(\alpha,\beta\) denote the
multiplicity vectors at \(uw,vw\), and put \(b=H(\{u,v,w\})\).
The four parts of~\eqref{eq:pairtrace} that contain \(w\) are
\[
                   z-\alpha-\beta+b,\qquad \alpha-b,\qquad \beta-b,\qquad b .
\]
Try all compatible pair labels and every \(b\) for which these are
between zero and their respective totals, subject to the capacity
at the top. Subtraction gives the other four traces. Check the
chains, private singletons for a common list, the eight assignments,
the merger of all three and each merger of two while fixing the
third. For the \(q-2\) choices of \(w\) the sum is
\begin{equation}\label{eq:triangles}
 \sum_{w\notin\{u,v\}}(z,\alpha,\beta,b)
       =\bigl(D-x-y,(k-1)x-m,(k-1)y-m,(k-2)m\bigr).
\end{equation}
For example, each occurrence counted by \(m\) has \(k_j-2\)
further points in its class \(j\).

A triangle label consists of the multiset of the three pair labels
and the top count \(b\). The following fact is why exclusions at a
specified incidence can sometimes be applied to a whole label.

\begin{lemma}\label{lem:roles}
The triangle label determines the profiles and pair data up to
permutation of the three points. Every actual copy realizes each
compatible choice of base edge and orientation used to represent
this label, after naming its points.
\end{lemma}
\begin{proof}
Halve the multiset of all six endpoint profiles to get the three
vertex profiles with multiplicity. Subtract the endpoints of any
edge to recover the opposite vertex profile. Every permutation of
the three edge positions is induced by a vertex permutation.
Matching two equal edge labels in either order therefore causes no
loss. For an oriented base whose endpoint profiles agree, exchanging
the two endpoints realizes the reversed order of the adjacent labels.
The top count is unchanged.
\end{proof}

The general generator can start at a least pair label, ordering the
other two only for equal base profiles. It registers the resulting
triangle at all three bases, with the reversed adjacent order too
when needed. For an actual triangle at a given base, its row must
occur in the actual sum~\eqref{eq:triangles}. Hence exclusion of
such an incidence rules out the triangle label by
Lemma~\ref{lem:roles}. The same reasoning applies to a pair at either
endpoint in~\eqref{eq:neighbour}. It would not be enough to store
only the total numbers of lists through each point.

\subsection{Four points and iteration}\label{sec:four}

Join triangles \(uvw\) and \(uvd\) at the \emph{same ordered} base
\(uv\). Choose any compatible pair label at \(wd\), and enumerate
the remaining two triangles \(uwd,vwd\) with those edge labels.
The two triangles at the base can be identical in type. For the
four-set itself there are four possible occupations, encoded by a
two-bit mask. Each sign may be absent or present once. Presence
requires a four-list of that sign through each of the four triangles.
Try every compatible mask, including zero and, when possible, both
signs. This specifies all containing counts. Use~\eqref{eq:invert},
the chain bounds, the prohibition of proper same-sign supersets of
contained short lists, the private singleton test and all sixteen
assignments.

If a triangle has a positive common four-list count on a sign,
it must extend to an occupied four-set of that sign. One extension
can witness this requirement for all four of its faces. Separately,
test~\eqref{eq:extend} at a triangle for the \(q-3\) remaining points,
using \emph{all} extensions, including unoccupied ones. Coordinates
with \(|S|=k_j\) have zero target and need not be included.

Iterate these tests, propagating each impossibility to the labels
that require it. The justification is induction over the deletions.
At the start every label of an actual minimum is available. If this
holds before a test, its actual extensions, with repetitions, supply
the required sums and occupied witnesses. By the preceding lemmas
no such label is deleted. This suffices at any stage where a
necessary sum becomes impossible. In particular at \(q=6,7\) only
the earlier tests on points and pairs are needed. A size guard
that prevents generating triangles while a case remains possible
reports that case as unresolved.

\subsection{Coverage of the general check}

There are \(\bin{45}6=8{,}145{,}060\) nonnegative signatures of
total at most 39 by stars and bars. Of these
\(2\bin{42}3-1=22{,}959\) have an empty side. Among the rest
\(\bin{22}3-1=1{,}539\) have equal triples, since the total of
one triple is at most 19. There are therefore
\[
       (8{,}145{,}060-22{,}959+1{,}539)/2=4{,}061{,}820
\]
two-sided representatives after exchanging signs, for each \(q\).
The program orders triples by total and then by the first two
entries. It intersects six sets of table rows, one per cumulative
bound, in order of \(r\) to evaluate \(\rho\).

\begin{computation}[General pass]\label{check:general}
For \(5\le q\le22\) there is no admitted all-four signature outside
\eqref{eq:grid}. For \(6\le q\le22\), every non-admitted two-sided
representative outside that grid is excluded by the necessary
tests. The 2,693,153 direct tests are distributed as in
Table~\ref{tab:general}.
\end{computation}

\begin{table}[htbp]
\centering\small
\caption{General check by palette size. The last two columns count
entries reaching pair tests and triangle generation, respectively.
The first count treats the two nonempty shores as ordered.}
\label{tab:general}
\begin{tabular}{rrrrr}
\toprule
\(q\)& Non-admitted off grid & Direct tests & Pairs & Triangles\\
\midrule
 6&705,768&353,028&986&0\\
 7&443,982&222,073&3,461&0\\
 8&337,512&168,838&5,544&568\\
 9&296,508&148,321&5,316&1,189\\
10&281,324&140,729&4,850&983\\
11&277,516&138,824&4,554&794\\
12&276,683&138,406&4,031&626\\
13&276,507&138,318&3,295&487\\
14&276,465&138,297&2,769&387\\
15&276,457&138,293&2,161&276\\
16&276,453&138,291&1,473&197\\
17&276,451&138,290&839&142\\
18&276,449&138,289&515&93\\
19&276,449&138,289&220&39\\
20&276,449&138,289&24&7\\
21&276,449&138,289&1&0\\
22&276,449&138,289&0&0\\
\bottomrule
\end{tabular}
\end{table}

\section{The 88 all-four checks}\label{sec:uniform}

Fix \((N,q,a)\) in~\eqref{eq:grid}. Work directly with \(a\)
positive and \(N-a\) negative four-sets, with no condition on
admission of this starting signature. We may suppose we have the
least violation of Section~\ref{sec:induction}. The test continues
to use the table on restrictions to smaller palettes.

\subsection{Starting labels and restrictions}

Only two coordinates, one for each sign, are needed for original
counts. Try every profile with positive entries bounded by the shore
sizes and total degree at least \(\lceil(q-1)/3\rceil\). For any
two profiles try all pair counts up to their componentwise minimum,
excluding the zero vector. Use the incident slot bounds, trace
capacities and private singletons as before. In particular, if a
pair occurs on one side, its multiplicity on the other side must
be strictly smaller than the degree on that other side at each
endpoint.

Try every compatible ordered pair of adjacent edges at each base.
For each multiset of three edge labels compute the triangle types
on its first visit. On each sign the common count ranges from zero
to the minimum of the three pair counts and \(q-3\). Check exact
traces, restrictions and private singletons. Register all compatible
orientations at each base by Lemma~\ref{lem:roles}. Apply the
two-coordinate versions of the sums for points, pairs and triangles.
In particular the global target for \(q\) point profiles is
\((4a,4(N-a))\). Propagate failure of these tests and require
occupied extensions of the signs indicated by common counts.

For one through four marks the following rule generates \(2,5,15,52\)
restriction patterns, respectively. In order, each mark receives
red, blue, a previously used free block, or the next new block.
Retain only patterns in which every free block has size at least
two. This orders the blocks by first appearance. On four marks the
program sometimes tests just the sixteen assignments. Auxiliary
lookups at \(q-3\), including one for the original signature, serve
only to turn on additional valid tests on four marks. None of those
lookups by itself excludes anything.

On four, five and six marks one can check the binary assignments by
subset sums. For each sign place the count of exact trace \(S\)
in byte \(|S|\) of a word indexed by \(S\), starting with byte zero.
Sum over all subsets of each index. A shore here has at most 23
occurrences, so no sum produces a carry. For a blue set \(B\) of
marked points read the positive counts at \(B\) and the negative
counts at its complement. These are precisely the surviving lists,
byte \(j\) giving residual length \(4-j\). Apply Lemma~\ref{lem:child}.
This includes the balanced assignments on six marks.

\subsection{A dictionary of four-point extensions}\label{sec:dictionary}

We give details of the information shared between different tests.
For a triangle \(F\) enumerate the extensions to four marks by
Section~\ref{sec:four}. Use every occupation mask allowed by its
faces and by the preceding sweep, initially all masks. After the
local tests use~\eqref{eq:extend} with 16 coordinates, one per
sign and subset of \(F\). This is a sum of \(q-3\) rows including
extensions with empty mask. Rows failing~\eqref{eq:delete} are
unavailable for further use at this face.

For an extension on \(X\) with distinguished face \(F\), let
\(f_1\le f_2\le f_3\le f_4\) be its sorted triangle labels, with
repetition, and let \(b\in\{0,1,2,3\}\) be its occupation mask.
The following two operations define the dictionary.
\begin{enumerate}
\item On accepting the extension from \(F\), in the slot for
\((f_1,f_2,f_3,f_4)\) and mask \(b\), set every bit \(i\) for which
\(f_i\) is the label of \(F\).
\item On a later lookup allow \(b\) if all four bits for that mask
are set in the previous completed sweep. Write the new sweep into
a separate, initially empty dictionary.
\end{enumerate}
For instance, on labels \((2,2,5,7)\) a visit from label 2 records
both first positions. We need evidence that a mask could survive
from every face. We do not infer that the four records used the
same underlying points or even the same orientation. The dictionary
maps the label tuple to a bucket and takes the union of bits there.
A collision can only allow additional masks.

In later sweeps selected occupied extensions must also pass the
tests below. These tests are made on specific records, keeping their
edge labels and their orientations. They do not reconstruct an
oriented four-set from the sorted multiset.

\subsection{The fifth point}\label{sec:fifth}

Fix a candidate \(X=F\cup\{d\}\) from the current list of extensions
of \(F\). For an exterior \(z\), let \(F\cup\{z\}\) range over that
list of available alternatives. In particular it can have the same
record as \(F\cup\{d\}\). Choose the label on \(dz\) and, for
each \(i\in F\), a compatible triangle on \(idz\), in all ways.
Two four-faces of the five points are now specified. For each of
the other three faces take every mask permitted by the previous
dictionary for its four triangle labels. The containing count of
all five points is zero. Hence~\eqref{eq:invert} gives all 32 trace
counts on each side. Check their bounds and all 32 assignments.

Write \(h(S)=h_X(S)\), suppressing the sign, and let \(R_z(S)\)
count the lists in \(h(S)\) containing \(z\). Retain the labels as
well as these subcounts in a fifth-point record. We must have
\begin{equation}\label{eq:fifth}
              \sum_{z\notin X}R_z(S)=(4-|S|)h(S).
\end{equation}
This is a sum of \(q-4\) terms in 30 coordinates, since \(R_z(X)=0\)
on each side. A record excluded as a summand by
Lemma~\ref{lem:cut} cannot be the record of an actual \(z\) for
this candidate.

\subsection{Two exterior points}\label{sec:sixth}

We need a further compatibility test even when the sum
\eqref{eq:fifth} has not been ruled out. Fix one surviving record
for \(z\). For another point \(w\notin X\cup\{z\}\), allow \emph{every}
surviving record, including the record for \(z\) itself. The points
are distinct but their records need not be.

Let \(D_{zw}(S)\) count lists of the chosen sign meeting \(X\)
in \(S\) and containing both exterior points. Abbreviate it to
\(D(S)\) in this subsection. Overlap and simplicity give
\begin{equation}\label{eq:overlap}
 \max(0,R_z(S)+R_w(S)-h(S))\le D(S)
 \le\min\left(R_z(S),R_w(S),\bin{q-6}{2-|S|}\right).
\end{equation}
Indeed, after fixing \(S,z,w\) the remaining \(2-|S|\) points must
lie outside all six marks. Thus \(D(S)=0\) for \(|S|\ge3\), and
at size two it is zero or one.

To enumerate the joint records first try the six two-point values
of \(D\) on each side, at most twelve free bits. Choose all compatible
labels for \(zw\) and then all compatible triangles \(izw\) for the
four \(i\in X\). The remaining values are forced by
\begin{align*}
 D(\{i\})&=H(\{i,z,w\})-\sum_{j\in X\setminus\{i\}}D(\{i,j\}),\\
 D(\varnothing)&=H(\{z,w\})-\sum_{i\in X}D(\{i\})
                           -\sum_{\substack{S\subseteq X\\ |S|=2}}D(S).
\end{align*}
Require~\eqref{eq:overlap} throughout and require each mask on
\(ijzw\) to be allowed by the previous dictionary. For each \(S\),
the counts according as neither exterior point, just \(z\), just
\(w\), or both occur are
\[
             h-R_z-R_w+D,\qquad R_z-D,\qquad R_w-D,\qquad D .
\]
This determines the six-mark traces. Check all 64 assignments.

For fixed \(z\), sum over \(w\notin X\cup\{z\}\). On each sign
we obtain from Lemma~\ref{lem:sum}
\begin{align}
 \sum_w (R_w(S)-D_{zw}(S))
     &=(4-|S|)(h(S)-R_z(S)) &&(|S|\le3),\label{eq:noz}\\
 \sum_w D_{zw}(S)
     &=(3-|S|)R_z(S) &&(|S|\le2).\label{eq:yesz}
\end{align}
These count the exterior points remaining on lists avoiding and
containing \(z\), respectively. There are \(q-5\) terms in
\(2(15+11)=52\) coordinates. Test them jointly by
Lemma~\ref{lem:cut}.

Two shortcuts are useful. First, for any positive \(R_z(S)\) with
\(|S|\le2\), equation~\eqref{eq:yesz} requires a positive \(D_{zw}(S)\).
Try a coordinate with few possible \(w\), examining first only \(w\)
with \(R_w(S)>0\). If none allow a positive overlap, the record
for \(z\) fails. Otherwise include all other \(w\) as well in the
joint sum.

Second, for each sign and each positive \(h(S)\) with \(|S|<4\),
\emph{including the empty trace}, there must be a surviving \(z\)
positive there by~\eqref{eq:fifth}. Search first where the fewest
records can witness this fact. A successful record can witness every
coordinate on which it is positive. Keeping credits already obtained
even if other records disappear is permissive. Failure to find a
witness on a required coordinate excludes the four-point candidate.

\subsection{When a face can be deleted}\label{sec:sweeps}

In the first two sweeps use fourth-point tests only. In each
subsequent sweep order the surviving triangle labels by increasing
number of accepted extensions in the preceding sweep, breaking ties
by decreasing integer label. Test an occupied candidate more deeply
at its earliest face in this order. A successful candidate credits
its occupied signs to all four face labels. If all those credits are
already present, the deeper test may be skipped. At the end of a
face's turn it must have an available extension and credits for each
sign of its positive common counts. In the first two sweeps use the
masks at that face itself for this requirement.

The deeper test uses Section~\ref{sec:fifth}, and also
Section~\ref{sec:sixth} if the number of generated fifth records
passing the local five-point tests does not exceed the sweep's
threshold. The successive thresholds are
\[
             120,\quad 300,\quad 700,\quad
             200{,}000,\quad 200{,}000,\quad 200{,}000,\quad 200{,}000.
\]
Omitting a test retains an option. After a sweep propagate deletions
by the smaller sums on points, pairs and triangles.

\begin{lemma}\label{lem:safe}
If a least violation in the grid exists, then every one of its
point, pair and triangle labels survives. At the end of each sweep
the dictionary allows the true mask of every actual four-set at
all four roles.
\end{lemma}
\begin{proof}
At initialization the enumeration includes all actual labels by
Sections~\ref{sec:local} and~\ref{sec:general}. A positive common
count has a genuine occupied witness. Initially no dictionary
restriction is imposed.

Assume that all actual labels and masks are available at the start
of a sweep. Visit an actual triangle in the stored orientation,
which is possible by Lemma~\ref{lem:roles}. Every exterior point
supplies a choice in the oriented join. All such choices pass the
local tests by descent, and together they supply the required sum
at this face. Thus each actual term survives the individual row
tests too.

If an actual term is tested further, every actual fifth point is
reached by the second join on this same oriented triangle. All its
four-faces have allowed masks by the induction hypothesis. The
actual records give~\eqref{eq:fifth}. For each such \(z\) and each
other exterior point \(w\), the actual double counts are among
the choices in~\eqref{eq:overlap} and the ensuing subtractions.
Together they supply~\eqref{eq:noz} and~\eqref{eq:yesz}. The rare
coordinate test cannot reject an actual record, nor can the
successive removals of failed records, since all actual partners
remain. Hence every required coordinate has a witness. This also
proves preservation when \(z,w\) give identical records.

For an occupied four-set, its earliest face has been visited by
the end of the turn of any of its faces, allowing equality of face
labels. At that earliest visit either the required credits already
existed or the true candidate supplied them. Hence no actual label
fails for lack of a credit. This argues inductively within the
sweep, so immediate removals do no harm. Delayed removals only
leave extra choices.

Every actual four-set, occupied or not, is therefore recorded from
every face. Equal labels set all their corresponding bits. Taking
unions can erase none of them. The next dictionary thus has the
claimed property, and the smaller sums preserve all actual labels
as before.
\end{proof}

\begin{computation}[Uniform grid]\label{check:uniform}
Every cell of~\eqref{eq:grid} ends in a contradiction to a necessary
sum. In each case the final global test cannot supply \(q\) point
profiles with sum \((4a,4(N-a))\). Table~\ref{tab:grid} records the
stage of failure.
\end{computation}

\begin{table}[htbp]
\centering\small
\caption{All 88 cells, indexed by palette size \(q\), total \(N\)
and smaller shore \(a\). A dash is a contradiction before the
first sweep. An integer is the last sweep reached. The last column
counts nonempty sum calls over the eight cells.}
\label{tab:grid}
\begin{tabular}{r*{8}{r}r}
\toprule
 & \multicolumn{4}{c}{\(N=38\)} & \multicolumn{4}{c}{\(N=39\)} & \\
\cmidrule(lr){2-5}\cmidrule(lr){6-9}
\(q\)& \(a=16\)&17&18&19& \(a=16\)&17&18&19 & Calls\\
\midrule
12&--&--&--&--&--&--&1&1&5,700\\
13&--&--&--&--&--&3&3&3&268,705\\
14&--&--&--&3&3&3&4&4&1,103,541\\
15&--&--&1&3&3&4&4&5&1,500,697\\
16&--&1&1&3&3&4&5&5&1,653,926\\
17&--&--&1&3&3&4&5&5&1,569,663\\
18&--&--&2&3&3&4&5&6&1,387,369\\
19&--&--&--&3&3&4&5&5&974,802\\
20&--&--&--&--&1&4&4&4&157,064\\
21&--&--&--&--&--&3&1&--&5,012\\
22&--&--&--&--&--&--&--&--&56\\
\bottomrule
\end{tabular}
\end{table}

The program reports an open case and fails verification if it
reaches the end of the schedule without a contradiction. It reached
a third sweep in 37 cells and invoked the sixth-point test in 35.
This does not show that six points are indispensable.

\subsection{Conclusion of the proof}

\begin{proof}[Proof of Proposition~\ref{prop:induction} and Theorem~\ref{thm:main}]
By Finite check~\ref{check:base} and the two-three split there is
no violation on at most five points. A least violation on six to
22 points has two nonempty shores. If it is outside the grid it
must be non-admitted by Finite check~\ref{check:general}, which
also excludes each such signature by necessary conditions. If it
is in the grid, Lemma~\ref{lem:safe} contradicts Finite
check~\ref{check:uniform}. These alternatives prove the simultaneous
statement. The induction uses only smaller palettes and, for
Lemma~\ref{lem:cross}, strictly smaller weight at the same palette.
The order of execution of the grid cells supplies no hypothesis.

Merger of missing pairs now excludes a jam of four-sets of any
palette size and total at most 39. The reduction of
Section~\ref{sec:upper} gives the claimed graph colouring for every
bipartition. The examples there supply the matching upper bound.
\end{proof}

\section{Verification and scope}\label{sec:replay}

The three finite checks are computational parts of the proof.
The argument above reduces the theorem to those checks. This section
identifies the inputs, the correspondence with the programs and
the tests needed to repeat the computation.

\subsection{Verification files}

The companion \file{Four-list-checks-v1.zip} contains two drivers,
16 source files, four inputs, 89 binary direction files, instructions
and manifests. Download it from
\begin{center}\small
\url{https://github.com/acastro98/research/releases/download/ep0629-n4-checks-v1/Four-list-checks-v1.zip}
\end{center}
Before extraction, check that the SHA-256 digest of the complete ZIP is
\begin{center}\small\ttfamily
1d4853ff52357d1e4ddc51ebc7cd440c4b9c2fa5eedeed1a29e812f6926818c4
\end{center}
Stop on a mismatch. Extract into a clean directory and inspect the files.
The SHA-256 digest
of \file{payload.sha256}, joining the two lines below, is
\begin{center}\ttfamily
fa1efcf2d7c84d163bc273c0217d4991\\
5b0e084484367560c2970e9958fee602
\end{center}
This manifest lists just the 111 computational files in increasing
path order, one lowercase SHA-256 digest, two spaces, a path beginning
with \file{./} and a line feed per file. The two tables in
\file{inputs/} give \(r\) followed by the six ordinary counts in
the order of \(t\), one row per line. The other inputs are the
two explicit examples of Section~\ref{sec:upper}. The programs use
no earlier-order computation or external optimization software.
No inference depends on the method used to propose a row or a
direction.

\begin{table}[htbp]
\centering\small
\caption{Where to inspect the finite proof. Source names without
a directory are relative to \file{src/}, except for the two drivers
in the final row, which are in the top directory.}
\label{tab:code}
\begin{tabular}{@{}p{0.40\linewidth}p{0.54\linewidth}@{}}
\toprule
Obligation & Implementation\\
\midrule
Upper examples and five-point base &
\file{upper.py}, \file{five.py}\\
Admission and residual lengths &
\file{common.hpp}, especially \file{init} and \file{Child::open}\\
General census and pair projections &
\file{mixed.cpp}, \file{layers.hpp}\\
Forced intersections and inequalities &
\file{audit.hpp}, especially \file{forced}, \file{joint}, \file{local}\\
Triangles, four-sets and their sums &
\file{extension.hpp}, \file{full.hpp}, \file{mean.hpp}\\
Individual deletions and directions &
\file{cuts.hpp} (\file{realise}), \file{hints.hpp}\\
Uniform labels and schedule &
\file{facts.hpp}, \file{uniform.cpp}\\
Binary assignments and role bits &
\file{mark.hpp} (\file{words}, \file{Member})\\
Oriented joins and sweeps &
\file{engine.hpp} (\file{collect}, \file{more}, \file{cycle})\\
Two exterior points &
\file{last.hpp} (\file{unions}, \file{nextpoint}, \file{require6})\\
Execution and completeness of logs &
\file{verify.py}, \file{gather.py}\\
\bottomrule
\end{tabular}
\end{table}

\subsection{What the direction files can do}

Table~\ref{tab:code} separates generation of rows from testing their
sums. Calls of \file{realise} with nonempty row sets are numbered
from one in each run. Each file in \file{hints/} selects some of
these calls. At a gap the call leaves everything possible. At a
selected call perform the elementary cuts of Section~\ref{sec:cuts},
repeating them until stable or contradictory, then apply the given
directions in order. The expected outcome bit is compared with the
computed answer only at the end. Disagreement or an unused supplied
direction aborts verification. The bit cannot make the checker
reject a row.

For precision, integers in a file have little-endian base-128
digits, the high bit of each non-final byte set. Read a positive
gap from the preceding selected call, initially from zero. At that
call read twice the direction count plus the expected bit (one for
a still possible sum). Each direction gives strictly increasing
one-based coordinate indices, each followed by twice the magnitude
of its nonzero coefficient plus one if negative. A zero index ends
the direction. At most 48 directions are allowed per call. Continue
with the next gap. A zero gap ends the sequence and is followed by
the final call count and end of file.

\subsection{Arithmetic and indexing}

The integer widths and tests below concern only the specified
domain. Assertions must be enabled.
\begin{itemize}
\item Raw counts are at most 39. In Lemma~\ref{lem:cut} the targets
are bounded by 156 per coordinate and there are at most 52
coordinates. Coefficient magnitudes are below \(11{,}000{,}000\).
Products are widened before multiplication, and
\(52\cdot156\cdot11{,}000{,}000\cdot22<2^{42}\), leaving room for
differences in signed 64-bit arithmetic.
\item Products of counts on opposite sides in the general test are
at most \(19\cdot20=380\). The charge in~\eqref{eq:charge} after
scaling is at most \(6\cdot380\). Centred local coordinates are
bounded in magnitude by \(21\cdot6\cdot380=47{,}880\), with at most
\(12+6+2\cdot9=36\) of them. The global inequalities use at most
\(22\cdot380\). The joint test uses at most 800 additions, and
the simpler point test at most 1,200 additions to an initial row,
with row coordinates bounded there by \(22\cdot39\). Coefficients
fit in signed 32 bits and dot products in signed 64 bits.
\item The largest common denominator used for chains is
\(\prod_{j=1}^4\bin{21}j=35{,}103{,}820{,}500\). Even 39 times
this fits in signed 64 bits. Layer counts use binomial coefficients
on at most 22 points.
\item Sorted edge triples have an exact radix encoding with radix
less than \(2{,}000{,}000\), whose cube fits in signed 64 bits.
For at most 610 live edge labels a dense index for sorted ranks
\(0\le i\le j\le k\) is
\(\bin{k+2}3+\bin{j+1}2+i\). The offsets count triples of smaller
maximum and, at that maximum, pairs of smaller second rank. The
code checks the ranges against the exact table. The deliberately
many-to-one four-face dictionary of Section~\ref{sec:dictionary}
uses unsigned arithmetic modulo \(2^{64}\) and \(2^{25}\) buckets.
\end{itemize}

\subsection{Reproduction}

Use a 64-bit environment, Python 3.9 or later with its standard
library, and a C++17 compiler supporting GCC or Clang bit-count
builtins. Set \file{CXX} to the compiler executable if needed.
In the extracted \file{four-list-checks/} directory, first run
\begin{verbatim}
umask 077
shasum -a 256 payload.sha256
\end{verbatim}
Continue only if the digest matches the one in Section~8.1.
Use a fresh output path and stop if any command fails.
\begin{verbatim}
shasum -a 256 -c payload.sha256 &&
shasum -a 256 -c SHA256SUMS &&
python3 -BS verify.py ../my-check &&
python3 -BS gather.py ../my-check
\end{verbatim}
On GNU systems \file{sha256sum} can replace \file{shasum -a 256}.
The verification driver rebuilds the two
examples, recomputes the base, compiles the programs, runs the
general check and then all 88 cells. Its final line must be
{\small\begin{verbatim}
PASS 5-point base, mixed induction, 88 roots and both 40-vertex constructions
\end{verbatim}
}
The second driver checks the output and log digests, the exact
set of cases and their counts. It does not rerun the deductions.
For a partial test, append \file{-{}-cases n38q12a16} to the
verification command, using another fresh output path. Such a run
is labelled \file{PARTIAL}. To repeat with additional arithmetic
and bounds checks on a supported compiler use \file{-{}-instrument}.
The verification requires a complete successful run for every case,
with no open entry, bad input, failed assertion or missing result.

A complete serial run with Python 3.9.6 and Apple Clang 17 on
64-bit Arm took 3,210.30 seconds elapsed including compilation.
Across the general run and the 88 uniform runs there were
16,238,090 nonempty sum calls, 9,410,374 selected calls and
6,626,359 extra directions. These figures help detect different
executions. Neither matching counts nor matching hashes establish
the mathematical validity of a deletion.

\subsection{Controls and limits}

For the two examples the checker finds no split among 2,048 and
4,096 assignments, respectively, and finds a split after every
single deletion. It also constructs the minimal sets hitting all
positive lists, successively adjoining a member of the next list
and retaining only minimal sets. This works since every hitting set
of a longer prefix contains both a minimal hit of the preceding
prefix and a member of the new list. There are 20 and 24 minimal
hits, respectively, all of size four, each containing a negative
list.

Two negative controls can be reproduced without running the large
cases. After the partial test above, giving its output alone to
\file{gather.py} must fail for missing cases. In a separate disposable
copy of the verification files remove the last byte of
\file{hints/n38q12a16.hint}. The manifest must fail. Running the
same partial test on that damaged copy with a fresh output path
must also fail, at the end-of-file check on the call count. Never
use a modified copy for accepting the computation.

A different risk is losing a true placement even when the file
format is correct. In separate development tests the four-point
sweeps were run on the known 40-list examples, restricting the
lower labels to genuine ones, allowing the larger total and
adjusting the shore bound to 24. True oriented placements were
retained even when all dictionary keys were sent to one bucket.
A mutation crediting only the first of several equal face labels
failed the first dictionary check. Additional tests refined the
point labels to exercise all five equality patterns among four
faces. These diagnostics are outside the verification files.
They test specific implementation errors and carry no part of the
proof.

\subsection{What remains to be trusted}

The mathematical claim depends on correct enumeration, compilation
and execution of the three finite checks. The programs check each effective direction by integer arithmetic.
A lost actual extension, an invalid restriction, or a gap in
coverage would require reopening the claim. There is no
proof-assistant formalization or claim of independent human
verification. The result concerns ordinary four-list colouring
and total order only. The classification at order 40 and the general problem for
other list sizes are outside its scope.

\section*{Contributions and use of AI}

Adrián Castro Puertas chose the question and its scope and authorized
the research and drafting. OpenAI Codex developed the mathematical
argument and verification programs, performed the computations and
drafted the text. A separate ChatGPT Pro session reviewed an earlier
manuscript, ran the computational checks and assessed two subsequent
clarifications. This AI review may have shared prior context.

\end{document}

%% file: estilo.tex
\usepackage[margin=27mm,top=26mm,bottom=26mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,graphicx}
\definecolor{ink}{rgb}{0.10,0.17,0.22}
\definecolor{teal}{rgb}{0,0.34,0.34}
\definecolor{rulegray}{rgb}{0.52,0.61,0.65}
\usepackage[unicode=true,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=teal,bookmarksopen=false]{hyperref}
\newcommand{\ResearchSetup}[5]{%
  \title{#1}\author{#2}\date{}%
  \hypersetup{pdftitle={#1},pdfauthor={#2},pdfsubject={#4. #5}}%
  \def\ResearchTitle{#1}\def\ResearchAuthor{#2}%
  \def\ResearchShort{#3}\def\ResearchArea{#4}\def\ResearchStage{#5}}
\newcommand{\ResearchOpening}{%
  \markboth{\ResearchShort}{\small\itshape\ResearchShort\hfill\ResearchArea\qquad}%
  \thispagestyle{plain}%
  \pdfbookmark[1]{\ResearchTitle}{firstpage}%
  \begin{center}
  {\small\sffamily\color{teal}\MakeUppercase{\ResearchStage}\quad / \quad\MakeUppercase{\ResearchArea}\par}
  \vspace{8pt}
  {\LARGE\bfseries\ResearchTitle\par}
  \ifx\ResearchAuthor\empty\else\vspace{7pt}{\large\ResearchAuthor\par}\fi
  \end{center}}